\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,color}
\definecolor{ink}{rgb}{.06,.23,.31}
\usepackage[colorlinks=true,allcolors=ink,pdftitle={Sharp clique-free bounds for rational distances in the plane}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathrm{H}_8}
\newcommand{\inv}{\iota}
\newcommand{\cl}[1]{\langle #1\rangle}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Sharp clique-free bounds for rational\\[3pt] distances in the plane\par}
\medskip
{\normalsize Submitted by Lukas Koebis\par}
\smallskip
{\small 17 December 2026}
\end{center}
\begin{abstract}
How many pairs among $n$ planar points can be at rational distance if no four points have all six distances rational? Assuming a uniform bound for common rational neighbours of eight points away from certain lines and circles, the answer for large $n$ is $\floor{n^2/4}+n-3$. The unique extremal graph is complete tripartite with one part of size two and the other parts balanced. We determine the answer for every fixed forbidden clique $K_r$ with $r\ge3$ and classify the possible dense graph limits under the same hypothesis. The constructions, including two infinite families of induced complete multipartite graphs, are unconditional. On a circle the sharp bound is $\floor{n^2/4}$ for $n\ge8$ and $2(r-1)<n$. We verify this circle theorem in Lean.
\end{abstract}

\section{The extremal problem}
For a finite set $P\subset\R^2$ let $G(P)$ have vertex set $P$, with $xy$ an edge precisely when $x\ne y$ and $|x-y|\in\Q$. Write $e(P)$ for its edge count. We allow collinear points and also give the result under the convention of no three collinear points used in \cite{sol}. Let $T(m)$ be the balanced complete bipartite graph on $m$ vertices, and write $\vee$ for the graph join, which adds every edge between two disjoint graphs. Put
\[
 F_h(n)=\floor{(n-h)^2/4}+h(n-h)+\binom h2 .
\]
This counts the edges of $K_h\vee T(n-h)$. In particular $F_2(n)-1=\floor{n^2/4}+n-3$. The sole geometric hypothesis $\HH$ is stated in Section~\ref{sec:input}.

\begin{theorem}\label{thm:main}
Assume $\HH$. Fix $0<\varepsilon<1/2$. For all sufficiently large $n$ the following table gives the maximum of $e(P)$ over $n$-point sets with $G(P)$ free of $K_r$, and all equality cases up to graph isomorphism.
\[
\renewcommand{\arraystretch}{1.22}
\begin{array}{c|c|c}
r & \text{maximum} & \text{extremal graph}\\ \hline
3 & F_0(n)& T(n)\\
4 & F_2(n)-1 & \overline K_2\vee T(n-2)\\
5 & F_2(n) & K_2\vee T(n-2)\\
6\le r\le (1/2-\varepsilon)n & F_3(n) & K_3\vee T(n-3)
\end{array}
\]
If no three points are collinear, the row for $r=5$ applies also to the last range. All lower bounds hold unconditionally. The first row holds for every $n$ by Mantel's theorem and the construction below.
\end{theorem}

\begin{theorem}\label{thm:circle}
Let $n\ge8$, $r\ge3$ and $2(r-1)<n$. Among $n$ concyclic points with $G(P)$ free of $K_r$, the maximum is $F_0(n)$, attained on the unit circle. The unique extremal graph is $T(n)$. This holds unconditionally.
\end{theorem}

The coefficient $1/2$ in the range cannot be increased by any fixed positive amount in the planar problem. Two cliques of sizes close to $(1/2+\eta)n$ and $(1/2-\eta)n$ can be placed on a line with irrational offset and integral spacings. They give $(1/4+\eta^2)n^2+O(n)$ edges for $0<\eta<1/2$.

\newpage\noindent The proof separates two scales. First we delete $o(n^2)$ edges to obtain induced cliques and complete bipartite graphs on disjoint vertex sets. In a candidate for equality, almost all vertices then lie in a single complete bipartite graph on a circle. Next we bound the number of remaining vertices by a constant and determine exactly when three of them can share many neighbours on the circle. The matching examples require control of both the rational and the irrational distances.

\section{The arithmetic input}\label{sec:input}
Call a line or a positive-radius circle a \emph{support}. For a circle $S$ of centre $c$ and radius $R$, put $\inv_S(p)=c+R^2(p-c)/|p-c|^2$ for $p\ne c$.

\medskip
\noindent\textbf{Hypothesis $\HH$.}
There is an absolute constant $E$ such that for any eight distinct planar points $U$, all but at most $E$ points of the plane at rational distance from every point of $U$ lie on the union of the following supports.
\begin{itemize}
\item[$\bullet$] Lines containing at least four points of $U$.
\item[$\bullet$] Circles $S$ for which $U\setminus S\subseteq\{c,p,\inv_S(p)\}$ for some $p\ne c$.
\end{itemize}
No rationality of the coordinates or distances within $U$ is required. Each listed support contains at least four anchors, so at most $\binom83=56$ supports are listed. Indeed any three distinct planar points determine a unique support.

\medskip
Bernhard \cite[Definition 1.1 and Theorem 1.6(b)]{ber} obtains this assertion with $E=2C(8)+4C(4)$ under his uniform Lang hypothesis $\mathrm{UL}(C)$. His restriction on lines is stronger, since he requires the off-line anchors to be covered by two reflected pairs. His Sections 2.3--2.4 describe the connection with the Lang part of the December 2026 statement \texttt{UniformBombieriLang.Statement} of Alp\"oge, an anonymous collaborator and Claude \cite{mit}. The independent Lean checks reported in \cite{mit} concern the formal statements. The geometric deduction in \cite{ber} and the planar argument here require separate review. We keep $\HH$ explicit throughout.

Both \texttt{RationalDistanceSetsLineOrCircle} and the anchored result in \cite{more} concern sets with \emph{all} pairwise distances rational. In the latter this condition appears in the definition of \texttt{IsAnchoredDistanceSet}. Here even the eight anchors may form an independent set. Bernhard's Proposition 7.1 and Example 7.2 describe the square classes on a circle and give infinite complete bipartite examples. Solymosi \cite{sol} credits Maehara with the infinite bipartite construction. Our construction in Section~\ref{sec:lower} prescribes additional common neighbours off that circle.

\section{Decomposing the graph}
A block will mean a set inducing a clique or a complete bipartite graph. Singletons are allowed. All deletions in this section are between blocks.

\begin{lemma}\label{lem:circle}
On a circle, $m$ points admit a partition into blocks with $O(m^{5/3})$ edges between blocks. Each nontrivial bipartite block produced by the construction has an extension on the same circle to which every remaining point on that circle has at most one neighbour in each part.
\end{lemma}
\begin{proof}
Identify the plane with $\mathbb C$. Lift a point $c+R(u+iv)^2$ to either unit vector $w=(u,v)$ representing it. Distinct points give linearly independent pairs over $\R$. The chord length for two lifts $w,z$ is $|[w,z]|$, where $[w,z]=2R\det(w,z)$, by the half-angle formula.

For two such vectors $p,q$, set $V=\Q p+\Q q$ and $\delta=[p,q]\ne0$. Writing a vector in the real basis $p,q$ gives
\[
 V^*=\{w\in\R^2:[w,V]\subseteq\Q\}=\delta^{-1}V,\qquad (V^*)^*=V.
\]
If $\delta$ is rational, $V=V^*$ and its lifts form a clique. Otherwise $V\cap V^*=\{0\}$ by comparison of the two coordinates in the basis. Lifts in the two spaces give a complete bipartite graph, since brackets of distinct lifts within one side are nonzero rational multiples of $\delta$ or $1/\delta$. A point outside both spaces has at most one neighbour in each. Two neighbours in the same space would span it over $\Q$ and force the point into its dual. This proves the extension assertion by taking all available lifts in $V\cup V^*$, including any omitted at earlier stages.

Take $L=\lceil m^{1/3}\rceil+1$. Whenever a space $V$ as above contains at least $L$ remaining lifts, remove all remaining lifts in $V\cup V^*$ as one block, splitting an edgeless block into singletons. At most $2m$ edges to later vertices are lost per step, in at most $m/L$ steps. In the residue, the common neighbours of any pair lie in the dual of its span. If there are two such neighbours their lifts span that dual, so there are fewer than $L$ common neighbours. Thus the residual degrees satisfy
\[
 \sum_x\binom{d_x}{2}\le L\binom m2 .
\]
Cauchy--Schwarz gives $O(m+m^{3/2}\sqrt L)$ residual edges. Deleting these and taking singleton blocks gives the claim.
\end{proof}

\begin{theorem}\label{thm:decomp}
Under $\HH$, every $n$-point set admits a partition into blocks with $O((1+E^{1/8})n^{15/8})$ edges between them. Each nonsingleton block lies on one support. Blocks from lines are cliques and those from circles are as in Lemma~\ref{lem:circle}.
\end{theorem}
\begin{proof}
For each vertex $z$ let $b_z$ be the least number of neighbours left uncovered by at most 21 supports through $z$. Select eight distinct neighbours in order. Avoid previously selected points and each support determined by $z$ and two previously selected points. At each step there are at most $\binom72=21$ supports to avoid, leaving at least $(b_z-7)_+$ choices, where $x_+=\max(x,0)$. No support through $z$ contains three of the final eight points. Hence $z$ is exceptional in $\HH$ for this ordered tuple. Counting tuples with $z$ distinguished and applying H\"older gives
\[
 \sum_z(b_z-7)_+^8\le En^8,\qquad
 \sum_z b_z\le 7n+E^{1/8}n^{15/8}.
\]

Call a support rich if it contains at least $T=\lceil4\sqrt n\rceil+2$ points. There are finitely many, since each contains a triple. The number of edges on no rich support is at most $\sum_z b_z+21nT$, by using the chosen covers and counting the neighbours on their small supports.

Let the $q$ rich supports have sizes $m_1\ge\cdots\ge m_q$, with $M=\sum_jm_j$, and let $t_x$ count rich supports through $x$. Distinct supports intersect at most twice, so
\[
 M^2/n\le\sum_x t_x^2\le M+2q^2\le M+2M^2/T^2 .
\]
Thus $M\le 2n$ and $q=O(\sqrt n)$. Assign each covered point to its first rich support. On support $j$ at most $2(j-1)$ points are assigned earlier, costing at most $\sum_j2(j-1)m_j=O(n^{3/2})$ edges in total. Uncovered points become singleton blocks. On a line, rationality of the difference of signed coordinates is an equivalence relation, giving disjoint cliques. Apply Lemma~\ref{lem:circle} to the assigned sets on circles. Their sizes sum to at most $n$, so the additional cost is $O(n^{5/3})$.
\end{proof}

\newpage\section{An explicit bound on one circle}
We give a separate finite argument for Theorem~\ref{thm:circle}. A diamond is a complete graph on four vertices with one edge removed. In the notation of Lemma~\ref{lem:circle}, the determinant identity
\[
 [a,b][x,y]=[a,x][b,y]-[a,y][b,x]
\]
shows that if five of the six chords are rational, the sixth is rational too. Indeed, take $[x,y]$ to be the unknown bracket and divide by the nonzero $[a,b]$. Thus the graph on a circle has no induced diamond.

\paragraph{Graph bound.}
Let $G$ have $n$ vertices, $e$ edges, no induced diamond and clique number at most $k$. We claim that
\begin{equation}\label{eq:diamond}
 4e\le\max\{n^2,\,2kn-4k+2n\}.
\end{equation}
When $n\ge8$ and $2k<n$, the second term is smaller than the first since their difference is $(n-2)(n-2k)$. In this range we will also show that $4e\ge n^2-1$ forces $G=T(n)$ up to isomorphism.

We induct on $n$. If $G$ is triangle-free, Mantel's theorem gives the bound and equality case. Indeed the neighbours of a vertex of maximum degree $d$ form an independent set, so $e$ is at most the sum of degrees on the remaining $n-d$ vertices, at most $d(n-d)$. Equality at $\floor{n^2/4}$ forces both parts independent and all cross edges present, with balanced sizes. The empty graph is immediate.

Otherwise take a maximum clique of size $t\ge3$ and put $b=n-t$. Every outside vertex has at most one neighbour in the clique. Two neighbours and a non-neighbour there would induce a diamond, and adjacency to all would contradict maximality. Writing $e'$ for the edges outside, we have
\[
 4e\le 2t(t-1)+4b+4e'.
\]
For $b<t$, use $4e'\le 2b(b-1)$ to obtain $4e\le 2tn-4t+2n\le 2kn-4k+2n$. This case cannot occur if $2k<n$.

For $b\ge t$, apply \eqref{eq:diamond} inductively to the outside graph with clique bound $t$. Subtracting the resulting upper bound for $4e$ from $n^2$ gives
\[
 n^2-4e\ge \min\{(t-2)(2b-t),\ (n-6)(b-t)\}.
\]
Both terms are nonnegative. If $n\ge8$ and $2k<n$, then $b>t$ and both terms are at least two. This proves the claim and excludes equality in the presence of a triangle.

\paragraph{Attainment.}
For positive integers $j$ use unit lifts $w_j=(u_j,\sqrt2 v_j)$ and their quarter turns, where $u_j=(2j^2-1)/(2j^2+1)$ and $v_j=2j/(2j^2+1)$. On the unit circle the bracket of two distinct lifts in the same family is a nonzero rational multiple of $\sqrt2$, since the ratios $u_j/v_j=j-1/(2j)$ strictly increase. Across families its absolute value is $2(u_i u_j+2v_i v_j)$, positive and rational. Thus the two families give disjoint parts of an infinite induced complete bipartite graph. This proves Theorem~\ref{thm:circle}.

\newpage\section{From a large block to exact bounds}\label{sec:upper}
We argue along arbitrary sequences with $n\to\infty$ and with $r$ in the stated range. By the constructions of Section~\ref{sec:lower}, it suffices to consider graphs with at least $\floor{n^2/4}$ edges. We now assume $\HH$ and apply Theorem~\ref{thm:decomp}.

Let $s$ be the largest size of a bipartite block produced by the partition, taking $s=0$ if none occurs. A clique block of size $t$ has at most $(1/4-\varepsilon/2)nt$ edges since $t<r$. A bipartite block of size $t$ has at most $st/4$ edges. Summing and restoring $o(n^2)$ deleted edges gives
\[
 n^2/4-O(1)\le n\max\{(1/4-\varepsilon/2)n,s/4\}+o(n^2).
\]
Hence $s=n-o(n)$. This block lies on a circle $S$. Extend it to the full pair of dual spaces on $S$ from Lemma~\ref{lem:circle}, now using all points of $P$ on $S$. Denote its parts by $A,B$, let $m=|A|+|B|$, and set $H=P\setminus(A\cup B)$ and $h=|H|=n-m=o(n)$. Since at most $hn$ edges meet $H$, we have $|A||B|\ge n^2/4-o(n^2)$, so both parts have size $n/2+o(n)$.

\begin{lemma}\label{lem:outside}
Assume $\HH$ and put $L_0=E+112+2$. For either $D=A$ or $D=B$ the following hold for large $n$.
\begin{enumerate}
\item Any four distinct vertices of $H$ have at most $L_0$ common neighbours in $D$.
\item If three distinct vertices of $H$ have more than $L_0$ common neighbours in $D$, they are the centre $c$ of $S$ and an inverse pair $p,\inv_S(p)$ off $S$. They are collinear and form a triangle in $G(P)$. The centre sees all of $A\cup B$, and the other two have identical neighbours there.
\end{enumerate}
\end{lemma}
\begin{proof}
A vertex of $H$ on $S$ has at most one neighbour in $D$. Otherwise pad the three or four off-circle vertices to eight anchors using distinct vertices of the part opposite $D$. Every common neighbour in $D$ remains a common neighbour of the eight. Each listed support other than $S$ meets $S$ in at most two points. More than $L_0$ common neighbours thus force $S$ itself to be listed. Four off-circle anchors preclude this and three force precisely the indicated triple.

For a common neighbour $x$ on $S$, $R=|x-c|$ is rational. Write $t=|p-c|/R$. The identity $|y-p|=t|y-\inv_S(p)|$ for every $y\in S$, applied at $x$, gives $t\in\Q$. The three lengths within the triple are $Rt,R/t,R|t-1/t|$. This also proves the adjacency assertions.
\end{proof}

Write $d_x=|N(x)\cap H|$ for $x\in A\cup B$ and $J=\sum_xd_x$. By counting common neighbours,
\[
 \sum_x\binom{d_x}{4}\le 2L_0\binom h4,\qquad
 J\le 3m+O_{E}(h m^{3/4}).
\]
Indeed $(d_x-3)_+^4\le24\binom{d_x}4$, so H\"older gives the second inequality. Consequently
\[
 \floor{n^2/4}\le e(P)\le (n-h)^2/4+3m+O_E(hm^{3/4})+\binom h2 .
\]
If $h$ were unbounded, pass to a subsequence on which $h\to\infty$. Subtract $n^2/4$ and divide by $hn$ to obtain $0\le-1/2+o(1)$, a contradiction. Thus $h=O(1)$. Only $O_E(1)$ vertices can now see four or more members of $H$, so
\begin{equation}\label{eq:large}
 e(P)\le n^2/4+(3-h/2)n+O_E(1).
\end{equation}
For $h\le3$ the direct bound $e(P)\le F_h(n)$ is stronger, with equality exactly for a balanced core joined to a clique on $H$. Since $F_h(n)=n^2/4+hn/2+O(1)$ for bounded $h$, this proves the last row of Theorem~\ref{thm:main} without the collinearity restriction.

\paragraph{Excluding three or four outside vertices.}
For all remaining cases with $r\ge4$, the target is $n^2/4+n+O(1)$. By \eqref{eq:large} we need only consider $h\le4$. Call a triple in $H$ frequent if it has more than $L_0$ common neighbours in at least one part. If none is frequent, $J\le 2m+O_E(1)$, by a union bound over triples. For $h=3,4$ this gives
\[
 e(P)\le n^2/4+(2-h/2)n+O_E(1),
\]
which falls short. A frequent triple is impossible under no three collinear, and is also impossible for $r=4$ since it forms a clique with any common neighbour.

For $r=5$, at most one triple is frequent when $h\le4$. Indeed two distinct inverse pairs off $S$ are disjoint and both triples would require the centre. This one triple cannot have common neighbours in both parts, since a cross edge would complete a $K_5$. In the part with no common neighbour, every vertex sees exactly one member of the triple by Lemma~\ref{lem:outside}. In the opposite part it sees at most three. For $h=3$ this gives $J\le 2m+o(n)$. For $h=4$ the corresponding bounds are two and, with $O_E(1)$ exceptions, three, giving $J\le 5m/2+o(n)$. In either case $e(P)\le n^2/4+n/2+o(n)$.

\paragraph{Equality with two outside vertices.}
We are left with $h\le2$, and $h<2$ falls short. For $r\ge5$ the bound $F_2(n)$ forces the stated join at equality. For $r=4$ that join contains a $K_4$, so the bound decreases by at least one. If the two outside vertices are adjacent and the total is at least $F_2(n)-1$, at most one edge between $H$ and the core is missing. Each large part still has a common neighbour of the outside pair, producing a $K_4$. Thus the outside pair is independent, every edge to the core is present and the core is balanced. This completes the upper bounds.

\section{Unconditional constructions}\label{sec:lower}
We construct an infinite induced complete bipartite graph on a circle with two prescribed common neighbours off it. We arrange that these neighbours can be either adjacent or nonadjacent, and in the first case add a third common neighbour.

Let $\rho=1$ or $2$, $R=\sqrt\rho$ and take $S$ centred at zero with radius $R$. Mark the real points $p=3R$ and $q=R/3$. For $z=R(u+iv)^2$ with $u,v>0$ and $u^2+v^2=1$, put $X=|z-p|^2$. Then $|z-q|=|z-p|/3$ and
\[
 a=4\rho,\quad b=16\rho,\quad
 u^2=\frac{b-X}{12\rho},\qquad v^2=\frac{X-a}{12\rho}.
\]
Let $\cl{w}$ denote the class of $w\in\Q^\times$ modulo rational squares, represented in the table by a squarefree integer. We want infinitely many rational squares $a<X<b$ in each of two families per row, with the indicated classes $(\alpha_i,\beta_i)=(\cl{u^2},\cl{v^2})$. The first family in both rows has the same seed $X_0=9$. The second comes from the first by taking the other intersection of the line through $p$ and $z$ with $S$.
\begin{equation}\label{eq:seeds}
\renewcommand{\arraystretch}{1.2}
\begin{array}{cc|cc}
 \rho&D &(\alpha_1,\beta_1)&(\alpha_2,\beta_2)\\\hline
 1&35&(21,15)&(15,21)\\
 2&23&(138,6)&(3,69)
\end{array}
\end{equation}

\begin{lemma}\label{lem:infinite}
Each of the four families in \eqref{eq:seeds} contains infinitely many distinct $X$.
\end{lemma}
\begin{proof}
For $X_0=9$, the pairs $(u^2,v^2)$ are $(7/12,5/12)$ and $(23/24,1/24)$ respectively, which give the first-family classes. In both rows $\cl{\alpha_1\beta_1}=\cl D$. Write $s=Da$, $t=Db$ and consider the cubic
\[
 y^2=f(x)=x(x+s)(x+t).
\]
At $x_0=-9D$ the value $f(x_0)=D^3X_0(X_0-a)(b-X_0)$ is a positive rational square by the class identity. Choose a rational point $P_0$ above $x_0$.

For a nonvertical rational line $y=\ell(x)$ meeting the cubic in three points with abscissae $w_1,w_2,w_3$ counted with multiplicity, factor $f(x)-\ell(x)^2$ and evaluate at a root $e\in\{0,-s,-t\}$. This gives
\begin{equation}\label{eq:line}
 (w_1-e)(w_2-e)(w_3-e)=\ell(e)^2 .
\end{equation}
In particular the third intersection of a tangent at a rational point with $y\ne0$ is rational and its abscissa is
\[
 d(x)=\left(\frac{f'(x)}{2y}\right)^2-s-t-2x
      =\frac{(x^2-st)^2}{4x(x+s)(x+t)} .
\]
Starting at $P_0$, repeat this tangent operation. The initial $x_0$ is odd and $s,t$ are even. Thus the first new abscissa is positive with 2-adic valuation $-2$. Whenever $v_2(x)<0$, the formula gives $v_2(d(x))=v_2(x)-2$, since the numerator has valuation $4v_2(x)$ and the denominator $2+3v_2(x)$. Hence we obtain infinitely many distinct positive abscissae $w$ with rational ordinates, and each $w-e$ is a nonzero square by \eqref{eq:line}.

Join the corresponding points to $P_0$ by secants. Discard the finitely many lines through a root point $(e,0)$ and the tangent at $P_0$. Infinitely many lines remain, since a line meets the cubic in at most three points. The third intersections are rational and give infinitely many distinct abscissae $x'$ since a point other than $P_0$ determines its line with $P_0$, and an abscissa gives at most two points. By \eqref{eq:line},
\[
 \cl{x'-e}=\cl{x_0-e}\qquad(e=0,-s,-t).
\]
Their signs force $-t<x'<-s$. Taking $X=-x'/D$ gives a rational square with $X-a$ and $b-X$ in the same respective classes as for the seed.

For the second family put $X'=64\rho^2/X$. This is a rational square in $(a,b)$ since $ab=64\rho^2$. Its corresponding half-angle coordinates satisfy
\[
 (u')^2=\frac{16\rho}{X}v^2,\qquad (v')^2=\frac{4\rho}{X}u^2.
\]
This gives exactly the second pair of classes in each row, and the map is injective. Geometrically, the product of the two distances to $p$ is $8\rho=|p|^2-R^2$, as in the secant formula. Both points lie in the upper semicircle, where the distance to $p$ determines the point uniquely. The classes differ, so the two intersections are distinct.
\end{proof}

Within a family the chord $2R|uv'-vu'|$ between distinct points is a nonzero rational multiple of $\sqrt{\rho D}$, which is irrational in both rows. Between the two families both products $\rho\alpha_1\beta_2$ and $\rho\beta_1\alpha_2$ are squares, so every cross chord is rational. The families are disjoint since their first classes differ. Both marked points see every circle vertex.

For $\rho=2$, $|p-q|=8\sqrt2/3$ is irrational, giving the second row of Theorem~\ref{thm:main}. For $\rho=1$ the marked points are adjacent and we may also add the centre, which is adjacent to all other vertices. This gives the third and fourth rows. Omitting all marked points gives the balanced bipartite examples on a circle. When the centre is omitted, split the infinite first family into two infinite sets. Keep one set and transform only the other by $X\mapsto64\rho^2/X$. No two retained points are secant partners through $p$, since the map exchanges the two classes and is an involution. A chord through $q$ has endpoints on opposite sides of the real axis unless it is a diameter along that axis. Thus there are no collinear triples. Taking finite subsets of the required sizes proves all lower bounds.

\newpage\section{What finite samples can detect}
The decomposition also identifies the limiting laws of fixed-size random induced subgraphs. A law here means a consistent collection of distributions, one for each sample size $k$, obtained by taking limits along a single sequence of point sets of growing size. Samples are ordered and taken uniformly without replacement.

\begin{corollary}\label{cor:limits}
On the unit circle the possible laws are exactly the following. Choose countably many disjoint intervals in $[0,1]$, of total length at most one. Designate each interval either as a clique or as a bipartite block split into two subintervals. Draw $k$ independent uniform numbers. Join two draws if they lie in the same clique interval or in opposite parts of the same bipartite interval. Under $\HH$, arbitrary planar sets have exactly the same possible laws.
\end{corollary}
\begin{proof}
Deleting $o(n^2)$ edges changes a fixed sample with probability $o(1)$ by the union bound. Use Lemma~\ref{lem:circle} or Theorem~\ref{thm:decomp} and sort the blocks by decreasing size, padding by empty blocks. Along a diagonal subsequence, the type of each block stabilizes and its size and part sizes divided by $n$ converge. Use the limiting proportions as interval lengths. Beyond the first $j$ blocks each block has mass at most $1/(j+1)$, so the chance of any sampled pair falling in a common tail block is at most $\binom k2/(j+1)$. For the first $j$ blocks convergence follows from the proportions, since sampling with replacement costs at most $\binom k2/n$ in collision probability. Letting $j$ grow proves necessity.

Conversely, the unit circle contains arbitrary finite complete bipartite graphs as induced subgraphs by Section~\ref{sec:lower}. It contains cliques of every order by using rational unit lifts, for example $((1-t^2)/(1+t^2),2t/(1+t^2))$ for rational $0<t<1$. Rotate each successive finite block to avoid all rational distances to earlier vertices, including zero. Each pair forbids only countably many angles. Thus every finite disjoint union is realized on the unit circle. For $n$ vertices use the first $\lfloor\sqrt n\rfloor$ intervals, round down each part size after multiplying by $n$, and fill with isolated vertices. The same sampling estimate proves convergence.
\end{proof}

The unconditional circle model therefore realizes every limiting law allowed by the planar bound. The extra vertices in Theorem~\ref{thm:main} are visible at the linear scale in the edge count, even though they disappear from every fixed-size sample.

\paragraph{Provenance.}
OpenAI Codex developed the arguments, searched for the examples and drafted this manuscript. Exact arithmetic checks cover finite instances of the constructions. Theorem~\ref{thm:circle}, including attainment and the equality case, was checked in Lean 4.34.1 with Mathlib revision \texttt{d13f23b7} as \texttt{CircleExtremal.sharp\_circle}. The planar result under $\HH$ and the limit classification have not been formalized. No independent human review is claimed.

\end{document}